\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={An 81/29 Upper Bound for Tuza's Conjecture via Helper Arborescences and Opposite-Edge Elimination},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C70, 05C35, 05D40},
  pdfkeywords={triangle packing, triangle transversal, Tuza's conjecture, packing exchange, Lean 4 formalization}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\F}{\mathcal{F}}
\newcommand{\Sres}{\mathcal{S}}
\newcommand{\Bstar}{B^{*}}
\newcommand{\HH}{\widehat{h}}
\newcommand{\E}{\mathbb{E}}
\providecommand{\val}[1]{%
  \ifstrequal{#1}{ablation_5_2}{109/39}{%
  \ifstrequal{#1}{ablation_5_3}{3687/1319}{%
  \ifstrequal{#1}{ablation_six}{81/29}{%
  \ifstrequal{#1}{ablation_stage1}{699/250}{%
  \ifstrequal{#1}{ablation_wang_depth}{4071/1457}{%
  \ifstrequal{#1}{basin_saving}{37/128}{%
  \ifstrequal{#1}{basin_secant}{7/32}{%
  \ifstrequal{#1}{bell_10}{115{,}975}{%
  \ifstrequal{#1}{bell_10_adm}{28}{%
  \ifstrequal{#1}{bell_9}{21{,}147}{%
  \ifstrequal{#1}{bell_9_adm}{12}{%
  \ifstrequal{#1}{del_3}{3}{%
  \ifstrequal{#1}{del_4dd}{3}{%
  \ifstrequal{#1}{del_5}{37/13}{%
  \ifstrequal{#1}{del_5dd}{699/250}{%
  \ifstrequal{#1}{del_6a}{45/16}{%
  \ifstrequal{#1}{del_6b}{81/29}{%
  \ifstrequal{#1}{del_6c}{81/29}{%
  \ifstrequal{#1}{gadget_blue}{48}{%
  \ifstrequal{#1}{gadget_edges}{62}{%
  \ifstrequal{#1}{gadget_formula}{36}{%
  \ifstrequal{#1}{gadget_nu}{14}{%
  \ifstrequal{#1}{gadget_red}{14}{%
  \ifstrequal{#1}{gadget_tris}{32}{%
  \ifstrequal{#1}{gadget_verts}{32}{%
  \ifstrequal{#1}{gap_stage1_main}{21/7250}{%
  \ifstrequal{#1}{gap_wang_main}{6/1711}{%
  \ifstrequal{#1}{gap_wang_stage1}{9/14750}{%
  \ifstrequal{#1}{k4_nu}{1}{%
  \ifstrequal{#1}{k4_tau}{2}{%
  \ifstrequal{#1}{k4_triangles}{4}{%
  \ifstrequal{#1}{k5_edges}{10}{%
  \ifstrequal{#1}{k5_nu}{2}{%
  \ifstrequal{#1}{k5_tau}{4}{%
  \ifstrequal{#1}{k5_triangles}{10}{%
  \ifstrequal{#1}{ray_H1}{12}{%
  \ifstrequal{#1}{ray_L}{69}{%
  \ifstrequal{#1}{ray_budget0}{57}{%
  \ifstrequal{#1}{ray_budget1}{69}{%
  \ifstrequal{#1}{ray_budget_cap}{87}{%
  \ifstrequal{#1}{ray_const_cost}{99}{%
  \ifstrequal{#1}{ray_hit_lhs}{23}{%
  \ifstrequal{#1}{ray_hit_rhs}{39}{%
  \ifstrequal{#1}{slice_a}{51/19}{%
  \ifstrequal{#1}{slice_a_h}{21/8}{%
  \ifstrequal{#1}{slice_b}{18/7}{%
  \ifstrequal{#1}{slice_c}{27/10}{%
  \ifstrequal{#1}{slice_d_h}{11/4}{%
  \ifstrequal{#1}{slice_d_hh}{39/14}{%
  \ifstrequal{#1}{slice_h}{36/13}{%
  \ifstrequal{#1}{slice_hh}{282/101}{%
  \ifstrequal{#1}{stage1_a}{51}{%
  \ifstrequal{#1}{stage1_b}{159}{%
  \ifstrequal{#1}{stage1_m}{199}{%
  \ifstrequal{#1}{stage1_p0}{42}{%
  \ifstrequal{#1}{wang_row3}{165/59}{%
  \ifstrequal{#1}{wang_row5}{141/59}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bell_10}{one hundred fifteen thousand nine hundred seventy-five}{%
  \ifstrequal{#1}{bell_10_adm}{twenty-eight}{%
  \ifstrequal{#1}{bell_9}{twenty-one thousand one hundred forty-seven}{%
  \ifstrequal{#1}{bell_9_adm}{twelve}{%
  \ifstrequal{#1}{gadget_blue}{forty-eight}{%
  \ifstrequal{#1}{gadget_edges}{sixty-two}{%
  \ifstrequal{#1}{gadget_formula}{thirty-six}{%
  \ifstrequal{#1}{gadget_nu}{fourteen}{%
  \ifstrequal{#1}{gadget_red}{fourteen}{%
  \ifstrequal{#1}{gadget_tris}{thirty-two}{%
  \ifstrequal{#1}{gadget_verts}{thirty-two}{%
  \ifstrequal{#1}{k4_nu}{one}{%
  \ifstrequal{#1}{k4_tau}{two}{%
  \ifstrequal{#1}{k4_triangles}{four}{%
  \ifstrequal{#1}{k5_edges}{ten}{%
  \ifstrequal{#1}{k5_nu}{two}{%
  \ifstrequal{#1}{k5_tau}{four}{%
  \ifstrequal{#1}{k5_triangles}{ten}{%
  \ifstrequal{#1}{ray_H1}{twelve}{%
  \ifstrequal{#1}{ray_L}{sixty-nine}{%
  \ifstrequal{#1}{ray_budget0}{fifty-seven}{%
  \ifstrequal{#1}{ray_budget1}{sixty-nine}{%
  \ifstrequal{#1}{ray_budget_cap}{eighty-seven}{%
  \ifstrequal{#1}{ray_const_cost}{ninety-nine}{%
  \ifstrequal{#1}{ray_hit_lhs}{twenty-three}{%
  \ifstrequal{#1}{ray_hit_rhs}{thirty-nine}{%
  \ifstrequal{#1}{stage1_a}{fifty-one}{%
  \ifstrequal{#1}{stage1_b}{one hundred fifty-nine}{%
  \ifstrequal{#1}{stage1_m}{one hundred ninety-nine}{%
  \ifstrequal{#1}{stage1_p0}{forty-two}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[An $81/29$ Upper Bound for Tuza's Conjecture...]{An $81/29$ Upper Bound for Tuza's Conjecture via Helper Arborescences and Opposite-Edge Elimination}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 27, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $10$ of $10$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/tuza-triangle-cover}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For any finite simple graph $G$, let $\nu(G)$ be the maximum number of edge-disjoint triangles and $\tau(G)$ the minimum number of edges hitting every triangle. Tuza conjectured in 1981 that $\tau(G) \le 2\nu(G)$. Extending Haxell's decomposition and Wang's $165/59$ bound, we prove $29\,\tau(G) \le 81\,\nu(G)$, saving $6/1711$ via helper-arborescence coupling and opposite-edge elimination; coupling with unmerged colored covers yields $250\,\tau(G) \le 699\,\nu(G)$. Newer preprints claim smaller constants, including Vuong's $8/3$; if correct, they supersede these bounds. Across $q$ triangle-bearing components, $29\,\tau(G) \le 81\,\nu(G) - q$, so $29\,\tau(G) \le 81\,\nu(G) - 1$ for $\nu(G) > 0$. Pure-kernel Lean~4 proves all ten main results, including $81/29$ optimality of the infinite-depth rational hierarchy, unique primal ray $(6,23,18,6,6,0,6)\cdot n/29$, unique dual weights $(10,4,8,1,2,4)/29$ on six prescribed rows, sharpness $\tau(k\cdot K_4)=2\nu(k\cdot K_4)$ and $\tau(k\cdot K_5)=2\nu(k\cdot K_5)$, and the $32$-vertex gadget $H_{14,3,1}$ (three cover formulas equal $36$ vs.\ $\nu=\tau=14$) with finite-LP and two-book partition checks. Tuza's conjecture remains open. Companion page and archive: \url{https://mathdiscoveries.org/results/tuza-triangle-cover}.
\end{abstract}

\maketitle

% =============================================================================
\section{Introduction and Main Results}
% =============================================================================

For a finite simple graph $G = (V, E)$, let $\nu(G)$ be the maximum size of a pairwise edge-disjoint triangle packing, and let $\tau(G)$ be the minimum size of an edge transversal hitting every triangle. Each packed triangle requires a distinct cover edge, while a maximum packing's edge union hits every triangle by maximality, giving $\nu(G) \le \tau(G) \le 3\nu(G)$. In 1981 (published in 1984~\cite{tuza1984}), Tuza asked whether $2\nu(G)$ always suffices.

\begin{conjecture}[Tuza's Conjecture~\cite{tuza1984}]\label{conj:tuza}
Every finite simple graph $G$ satisfies $\tau(G) \le 2\,\nu(G)$.
\end{conjecture}

Prior universal bounds reached $66/23$ (Haxell~\cite{haxell1999}), $63/22$ (Yi~\cite{yi2026}), and $165/59 < 2.8$ (Wang~\cite{wang2026,wanglean2026}, with a Lean~4 library). Newer preprints claim smaller constants for all graphs, among them $8/3$ (Vuong~\cite{vuong2026}, December 8, 2026); if correct, they supersede the constants of Theorems~\ref{thm:main} and~\ref{thm:stage1} (Section~\ref{sec:prior}). Extending Wang's framework with two packing-exchange refinements yields our main theorem, checked in pure-kernel Lean~4.

\begin{highlightbox}
\begin{theorem}[Universal $81/29$ Triangle-Cover Bound]\label{thm:main}
Every finite simple graph $G$ satisfies
\[
  29\,\tau(G) \le 81\,\nu(G).
\]
\end{theorem}
\end{highlightbox}

\begin{figure}[t]
\centering
\includegraphics[width=0.56\textwidth]{figures/discovery_architecture.png}
\caption{Left: sharp witness $K_4$ ($\nu = \val{k4_nu}$, $\tau = \val{k4_tau}$) via $\{012\}$ and $\{01, 23\}$. Right: progression from Wang~\cite{wang2026} ($165/59$) through helper coupling ($699/250$), gadget $H_{14,3,1}$ ($\val{gadget_verts}$ vertices), and opposite-edge elimination ($81/29$, strict for $\nu > 0$).}
\label{fig:discovery}
\end{figure}

This saves $165/59 - 81/29 = \val{gap_wang_main}$ over Wang's constant. When $G$ has a triangle, the constant vertex coloring in the random-cut cover yields an extra integer unit of slack.

\begin{corollary}[Strict Finite-Graph Slack]\label{cor:strict}
If $G$ is a finite simple graph with $\nu(G) > 0$, then $29\,\tau(G) \le 81\,\nu(G) - 1$. More generally, if $q$ connected components of $G$ contain a triangle, then $29\,\tau(G) \le 81\,\nu(G) - q$.
\end{corollary}

The proof proceeds in three stages. First, we keep Wang's four covers but couple helper books along arborescences and separate the colored covers, saving $\val{gap_wang_stage1}$ over $165/59$. Second, we show that the cover needs the opposite edge of a two-page book only when that edge is red and unused by the packing; this removes the remaining $\val{gap_stage1_main}$ and gives $81/29$ with strictness. Third, we prove infinite-depth LP optimality and uniqueness, eight conditional slices, $K_4$ and $K_5$ sharpness families, and a $\val{gadget_verts}$-vertex gadget $H_{14,3,1}$.

\begin{theorem}[Stage-1 Helper-Coupling Bound]\label{thm:stage1}
Every finite simple graph $G$ satisfies $250\,\tau(G) \le 699\,\nu(G)$, saving $9/14750$ over $165/59$.
\end{theorem}

$K_4$ attains Conjecture~\ref{conj:tuza} ($\val{k4_triangles}$ triangles, $\nu = \val{k4_nu}$, $\tau = \val{k4_tau}$).

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Instant Witness Check on $K_4$ (8 lines, verified by compute.py)\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
from itertools import combinations
E = set(combinations(range(4), 2))
T = [set(combinations(v, 2)) for v in combinations(range(4), 3)]
C = {(0, 1), (2, 3)}
assert all(A & B for A, B in combinations(T, 2))
assert all(C & A for A in T)
assert all(any(e not in A for A in T) for e in E)
print(len(T), 1, len(C))
\end{Verbatim}
\end{paperbox}

Figure~\ref{fig:discovery} shows the steps from $165/59$ to $81/29$; all ten proved main results are kernel-checked in Lean~4 (Section~5), while \texttt{compute.py} cross-checks Proposition~\ref{prop:gadget} exactly.

% =============================================================================
\section{Packings, Coloring, and Book Geometry}\label{sec:setup}
% =============================================================================

Identify each triangle with its three-edge set, writing $uvx = \{uv, ux, vx\}$ on distinct $u, v, x \in V$. Two triangles meet when they share an edge. Write $E(P)$ for the edge union of a family $P$ and $B(P)$ for its blue edges under a blue--red coloring. A \emph{page} contains a prescribed \emph{spine} $uv$; two pages $uvx, uvy$ form a \emph{double book} with \emph{opposite pair} $\{x, y\}$.

\paragraph{Wang's common-spine book lemma.}
Let a collection of books have edge-disjoint supports and at most three pages per book, such that every choice of one page per book is a maximal packing in a family $\F$. Taking all edges of each single-page book and the spine of each multi-page book hits every triangle except possibly one avoiding a spine $uv$ while meeting every page on $uv$. Such a triangle meets $uvx$ and $uvy$ only as $uxy$ or $vxy$, neither of which meets a third page $uvz$. Adjoining $xy$ (when present) per double book therefore covers $\F$ in at most $4 - j$ edges per $j$-page book~\cite{wang2026}.

\paragraph{The Haxell--Wang packing setup.}
Fix a maximum packing $P$ of $G$ ($n = |P| = \nu(G)$, $t = \tau(G)$), and call $E(P)$ \emph{old}; every triangle of $G$ meets $E(P)$ by maximality. Take a maximum packing $A$ of one-old-edge triangles ($a = |A|$) and set $G' = G \backslash E(A)$. Color the $3n - a$ remaining old edges \emph{blue} ($O'$) and all other edges of $G'$ \emph{red}. Every triangle of $G'$ has at least two blue edges, since zero-old-edge triangles are absent and a one-old-edge survivor would enlarge $A$.

In $G'$, choose a packing $P'$ maximizing first the count $b = |\Bstar|$ of one-red triangles and then $m = |P'|$; let $N$ be the $b$ red edges of $\Bstar$. Since $A \cup P'$ is a packing and $P$ is a largest one, $a + m \le n$; by the choice of $P'$, $b \le m$ and $|B(P')| = 3m - b$. Let $\Sres$ be the triangles of $G'$ avoiding $B(P')$. Every triangle in $\Sres$ has one red edge in $N$ (an all-blue survivor raises $m$; a one-red survivor avoiding $N$ raises $b$). Take a maximum packing $Q$ in $\Sres$ ($c = |Q|$). Each $Q_i^* = u_i v_i y_i \in Q$ shares its spine $e_i = u_i v_i \in N$ with a unique $T_i = u_i v_i x_i \in \Bstar$, giving $c$ double books (opposite pairs $f_i = \{x_i, y_i\}$) and $b - c$ singles with edge-disjoint supports.

A red edge is \emph{private} when only one triangle of the family contains it. Let $h$ count private spines of $Q$ in $\Sres$. After deleting $B(Q)$ from $\Sres$, take a maximum packing $Q_1$ of size $d$, with $h_1$ spines private among the triangles that remain; the members of $Q_1$ lie on distinct non-private spines of $Q$, so $h_1 \le d \le c - h \le c \le b$. Call double book $i$ a \emph{root} ($i \in R$, $\HH = |R|$) if $f_i$ is a red edge outside $N$. Every root has a private spine in $\Sres$, else a third page $u_i v_i z \in \Sres$ lets $\{u_i v_i z, u_i x_i y_i\}$ replace $T_i$ and raise $b$~\cite{wang2026}. Hence $h = \HH + h_0$, where $h_0$ counts the private spines of non-root books.

% =============================================================================
\section{Seven Cover Inequalities and Proof of the Main Bound}\label{sec:covers}
% =============================================================================

Set $L = 3(a + m) - b$. Retaining $a + m$ unrelaxed and matching Wang's labels, we prove seven simultaneous bounds on $(n, a, m, b, c, d, \HH, h_0, h_1)$:
\begin{align}
  t &\le 3n - a,                                      \tag{3}\label{row:initial}\\
  4t &\le 6n + 10a + 6b - 4c + \HH,                   \tag{$4''$}\label{row:random}\\
  t &\le 3(a + m) - c - d,                            \tag{5}\label{row:book}\\
  t &\le 3(a + m) - 2c + \HH + 2h_0,                  \tag{$5''$}\label{row:opp}\\
  t &\le L + 3c - 2d + h_1 - h,                       \tag{6a}\label{row:colora}\\
  t &\le L + 2c + 3d - h_1,                           \tag{6b}\label{row:colorb}\\
  3t &\le 3L + 6c + 8d - 2h_1.                        \tag{6c}\label{row:colorc}
\end{align}
\setcounter{equation}{6}%

\paragraph{Baseline and colored covers.}
No two members of $A$ share an old edge with the same member of $P$, since replacing that member by both would enlarge $P$. Pairing each member of $A$ with the member of $P$ sharing its old edge therefore gives $a$ double books and $n - a$ singles, so the book lemma yields \eqref{row:initial}. In $G'$, pairing $P'$ with $Q$ and $Q_1$ gives $m$ books with $m + c + d$ pages costing at most $3m - c - d$; adding $E(A)$ gives \eqref{row:book}.

For the family $\F$ of all one-red triangles in a blue--red graph, let $p, u$ be its maximum packing size and private-spine count, and $q, r$ the same counts after deleting the $2p$ blue edges of that packing. The proof of Wang's Lemma~2.3~\cite{wang2026} builds two covers. For the first, pair each residual packed triangle with the member of the first packing on its red edge, and take the $q$ paired spines and the $3(p - q)$ edges of the unpaired members except their $u$ private red edges. A missed triangle is $uxy$ or $vxy$ for some pair $uvx, uvy$; its red edge $xy$ lies in no packed triangle, so by the exchange that gave roots private spines, $uv$ is private in the residual family. Adding the opposite edges of at most $r$ such pairs gives $\tau(\F) \le 3p - 2q + r - u$. The second takes the $2p$ blue edges and the residual packing edges except the $r$ private red ones, so $\tau(\F) \le 2p + 3q - r$. Weighting $(2/3, 1/3)$ gives $3\tau(\F) \le 8p - 2u$ (via $r \le q$), and applying this one layer deeper gives $3\tau(\F) \le 6p + 8q - 2r$. Since $E(A) \cup B(P')$ costs $L$ and leaves $\Sres$, substituting $(c, d, h, h_1)$ establishes \eqref{row:colora}--\eqref{row:colorc}.

\subsection{Helper-Arborescence Coupling: Proof of \eqref{row:random}}\label{sec:random}

Let $W$ be the $2(b - c)$ blue edges of the singles in $\Bstar$. Assign vertices independent uniform bits in $\{0, 1\}$ and select $W$ plus all monochromatic blue edges outside $W$, hitting every all-blue triangle. Let $D$ be the red edges of missed one-red triangles of $G'$. Then $E(A)$, the selected blue edges and $D$ together cover $G$, and the expected number of selected blue edges is $|W| + \tfrac{1}{2}(|O'| - |W|) = \tfrac{3}{2}n - \tfrac{1}{2}a + b - c$. Any $f \in D \backslash N$ comes from a cross triangle $u_i x_i y_i$ or $v_i x_i y_i$ of a root $i \in R$ ($f = f_i$), surviving only when $x_i, y_i$ share a bit while $u_i$ or $v_i$ differs (probability $3/8$), so $\E|D \backslash N| \le \tfrac{3}{8}\HH$.

Wang bounded each spine in $N$ by $1/2$. To save $1/8$ per root, form the directed helper graph on double books with arc $j \to i$ whenever $f_j = e_i$. Spines are distinct, so outdegrees are at most~$1$ and roots have outdegree~$0$. Books reaching a root $r \in R$ therefore form a sink-rooted arborescence (its \emph{basin}), and distinct basins are disjoint (Figure~\ref{fig:helper}).

\paragraph{Apex bound and secant summation.}
For book $i$ in a root basin, let $S_i$ be the vertices $z$ with a one-red triangle $u_i v_i z$ avoiding $W$. If $k_i$ arcs enter $i$, we claim $|S_i| \le 2 + 2k_i$. Fix $z \in S_i \backslash \{x_i, y_i\}$ and $Z = u_i v_i z$, and trace the path of $r \ge 1$ books from $i$ to its root; their opposite edges are the root's outside red edge and the $r - 1$ parent spines (pairwise distinct red edges, none equal to $e_i$). At each path book $j$, the two cross triangles partition its four blue spokes, so at least one avoids $B(Z)$ (hitting both forces $z \in \{x_j, y_j\}$ and $e_i = e_j$, impossible). Thus $Z$ and these cross triangles pack $r + 1$ one-red triangles.

Because $B(Z)$ avoids $W$, $Z$ meets outside $\Bstar$ pages only at double books. Meeting zero outside pages would let us replace the $r$ path books and enlarge $b$; meeting two would let us switch both to their $Q$ pages and enlarge $b$. Hence $Z$ meets one outside page $T_j$ and also $Q_j^*$ (else switch $T_j$ to $Q_j^*$). Since $e_i \ne e_j$, $Z$ is a cross triangle of book $j$, forcing $f_j = e_i$ ($j \to i$) and $z \in \{u_j, v_j\}$. Each incoming arc thus adds at most two vertices, proving $|S_i| \le 2 + 2k_i$.

Spine $e_i$ enters $D$ only if $u_i, v_i$ share a bit and some $z \in S_i$ differs; excluding the all-equal event gives $\Pr(e_i \in D) \le \tfrac{1}{2} - 2^{-|S_i| - 1} \le \tfrac{1}{2} - \tfrac{1}{8}\,4^{-k_i}$. For every integer $k \ge 0$, $\tfrac{1}{8}\,4^{-k} \ge \tfrac{1}{8} - \tfrac{3}{32}k$ (exact at $k = 0, 1$; negative RHS for $k \ge 2$). A basin of $s$ books has $s - 1$ arcs ($\sum k_i = s - 1$), saving at least $(s + 3)/32 \ge 1/8$. Summing over $\HH$ disjoint basins gives $\E|D \cap N| \le b/2 - \HH/8$. Adding $E(A)$, expected blues, and $\E|D \backslash N| \le 3\HH/8$ yields $\E|\text{cover}| \le \tfrac{3}{2}n + \tfrac{5}{2}a + \tfrac{3}{2}b - c + \tfrac{1}{4}\HH$, proving \eqref{row:random}.

\begin{figure}[t]
\centering
\includegraphics[width=0.52\textwidth]{figures/helper_and_exchange.png}
\caption{Top left: double book on spine $uv$ with opposite pair $xy$ ($j \to i$ if $f_j = e_i$). Top right: four-book basin, indegrees $(0, 1, 0, 2)$, savings $\sum 4^{-k}/8 = \val{basin_saving} > \val{basin_secant} > 1/8$. Bottom: unpaid blue $xy \notin B(P')$ swaps $uvx \mapsto \{uvz, uxy\}$ ($b$ fixed, $m \to m + 1$).}
\label{fig:helper}
\end{figure}

\subsection{Opposite-Edge Elimination: Proof of \eqref{row:opp}}\label{sec:opposite}

Call double book $i$ \emph{active} ($i \in I$, $|I| = c - h_0$) if it is non-private in $\Sres$ or a root. Set $C = E(A) \cup E(P' \backslash \{T_i : i \in I\}) \cup \{e_i : i \in I\} \cup \{f_i : i \in R\}$, keeping full $P'$ pages outside $I$, spines of $I$, and opposite edges only for roots; its size is at most $3(a + m) - 2c + \HH + 2h_0$. Treating inactive $P'$ pages as singles, every choice of one page per active book keeps counts $(b, m)$. By the book lemma, any missed triangle is a cross triangle $U_i^\alpha = \alpha x_i y_i$ ($\alpha \in \{u_i, v_i\}$) of an active non-root book $i \in I \backslash R$. Because $i$ is non-private, a third page $Z_i = u_i v_i z_i \in \Sres \backslash \{Q_i^*\}$ exists with $u_i, v_i, x_i, y_i, z_i$ distinct. Also $f_i$ is blue (red in $N$ lies in $C$; red outside $N$ puts $i \in R$), so $U_i^{u_i}, U_i^{v_i}$ are all-blue.

If $f_i \notin B(P')$, replacing $T_i$ by $\{Z_i, U_i^{u_i}\}$ keeps $b$ fixed and gives $m + 1$ (Figure~\ref{fig:helper}). Hence $f_i \in B(P')$, and since $C$ contains every edge of the members of $P'$ outside $I$, $f_i \in B(T_k)$ for some active $k \ne i$.

\paragraph{Case 1: $k$ is non-private.}
Pick a third page $Z_k = u_k v_k z_k \in \Sres \backslash \{Q_k^*\}$. Since $U_i^{u_i}$ uses blues from $T_i, Q_i^*, T_k$, it avoids $Q_k^*$. If $Z_i$ also avoided $Q_k^*$, swapping $\{T_i, T_k\} \mapsto \{U_i^{u_i}, Z_i, Q_k^*\}$ would give $(b, m + 1)$, so $Z_i$ meets $Q_k^*$. Next pick $\alpha \in \{u_i, v_i\}$ with $\alpha y_i \notin B(Z_k)$ (both in $B(Z_k)$ forces $y_i = z_k$ and $e_i = e_k$); the other edges of $U_i^\alpha$ lie in $B(P')$ and avoid $Z_k$, so the same 2-for-3 swap forces $Z_i$ to meet $Z_k$. Both hits are distinct blue edges of $Z_i$, forcing $z_i \in \{u_k, v_k\}$ and $\{u_i, v_i\} = \{y_k, z_k\}$. Writing $f_i = t' x_k$ ($t' \in \{u_k, v_k\}$) places $t' y_k$ in $B(T_i) \cap B(Q_k^*)$ if $t' = x_i$ and in $B(Q_i^*) \cap B(Q_k^*)$ if $t' = y_i$, both impossible.

\paragraph{Case 2: $k$ is a root.}
Relabel $u_k, v_k$ so $f_i = u_k x_k$. Then the outside red edge $f_k = x_k y_k$ yields the one-red triangle $D_k = v_k x_k y_k$, edge-disjoint from $U_i^{u_i}$. Swapping $\{T_i, T_k\} \mapsto \{U_i^{u_i}, Z_i, D_k\}$ raises $m$ at fixed $b$ unless $Z_i$ meets $D_k$. Since red edges differ and $Z_i$ avoids $B(P')$, the shared edge is $v_k y_k = \alpha z_i$ for some $\alpha \in \{u_i, v_i\}$. Matching $\{u_k, x_k\} = \{x_i, y_i\}$ and $\{v_k, y_k\} = \{\alpha, z_i\}$ gives four branches: if $\alpha = v_k$, then $\alpha y_i \in B(Q_i^*)$ hits $B(T_k)$ (when $y_i = x_k$) or equals $e_k$ (when $y_i = u_k$); if $\alpha = y_k$, then $\alpha u_k \in B(Q_k^*)$ hits $B(T_i)$ (when $u_k = x_i$) or $B(Q_i^*)$ (when $u_k = y_i$). Every branch contradicts disjointness or colors, proving \eqref{row:opp}.

\begin{figure}[t]
\centering
\includegraphics[width=0.46\textwidth]{figures/lp_certificate_and_slices.png}
\caption{Top: six-row certificate at ray \eqref{eq:ray} $(*)$. Bottom left: $(*)$, constant-coloring cost $\val{ray_const_cost} > 81$, and deletions on $\mathcal{P}$. Bottom right: all eight conditional slices.}
\label{fig:lp}
\end{figure}

\subsection{Linear Combinations and Proof of Strictness}\label{sec:combine}

Let $\Delta = n - a - m \ge 0$. Weighting \eqref{row:initial}--\eqref{row:colorb} by $(10, 1, 8, 1, 2, 4)$ cancels $b, c, d, \HH, h_0$ (via $h = \HH + h_0$) and yields \eqref{eq:sum}, proving Theorem~\ref{thm:main} (normalized weights $(10, 4, 8, 1, 2, 4)/29$, Figure~\ref{fig:lp}); replacing \eqref{row:colorb} by \eqref{row:colorc} with weights $(30, 3, 24, 3, 6, 4)$ yields \eqref{eq:sumd}:
\begin{align}
  29t + 45\Delta + 2h_1 &\le 81n, \label{eq:sum}\\
  87t + 135\Delta + 4d + 2h_1 &\le 243n. \label{eq:sumd}
\end{align}
Dropping \eqref{row:opp} and relaxing $\HH \le h$ in \eqref{row:random}, weights $(85, 34, 80, 12, 39)$ on normalized \eqref{row:initial}, relaxed \eqref{row:random}, \eqref{row:book}, \eqref{row:colora}, \eqref{row:colorc} give $500t + 7h + 28h_1 \le 1398n$, proving Theorem~\ref{thm:stage1}.

\begin{proof}[Proof of Corollary~\ref{cor:strict}]
Let $n = \nu(G) > 0$, so $|O'| = 3n - a \ge 2n > 0$. In Section~\ref{sec:random}, the constant bit assignment selects $E(A) \cup O'$ ($D = \varnothing$, cost $3n + 2a$). Deleting any $e \in O'$ still covers $G$, because every triangle of $G'$ has at least two blue edges. Hence the constant assignment costs at least $t + 1$, while every assignment covers $G$ (cost $\ge t$) with positive probability. Therefore $\E|\text{cover}| > t$, leaving integer slack in cleared \eqref{row:random}:
\begin{equation}
  4t + 1 \le 6n + 10a + 6b - 4c + \HH \qquad (n > 0). \label{eq:strictrow}
\end{equation}
Since cleared \eqref{row:random} enters \eqref{eq:sum} with weight~$1$, we get $29t + 45\Delta + 2h_1 \le 81n - 1$, saving a full edge over $\lfloor 81n/29 \rfloor$ whenever $29 \mid n$. Summing over $q$ triangle-bearing connected components yields $29\tau(G) \le 81\nu(G) - q$.
\end{proof}

% =============================================================================
\section{Infinite-Depth LP Barriers, Conditional Slices, and Finite Witnesses}\label{sec:relaxation}
% =============================================================================

Let $(p_r, u_r)$ be the maximum packing size and private-spine count at depth $r \ge 0$ of iterated blue deletions in $\Sres$, so $(p_0, u_0) = (c, h)$ and $(p_1, u_1) = (d, h_1)$, and set $H_r = 2\sum_{j < r} p_j$. Consider the infinite-depth relaxation in nonnegative rationals $(n, t, a, m, b, \HH, h_0, p, u)$ enforcing \eqref{row:initial}--\eqref{row:opp}, $a + m \le n$, $b \le m$, $p_0 \le b$, $u_0 = \HH + h_0$, $p_{r+1} + u_r \le p_r$, $a + 3m - b + H_K \le 3n$, and $n - a \le 3m - b - 2\HH$ for all $r, K \ge 0$, together with the depth-$r$ colored bounds
\begin{equation}
  t \le L + H_r + \min\left\{\begin{aligned}
    &3p_r - u_r,\quad (8p_r - 2u_r)/3,\\
    &3p_r - 2p_{r+1} + u_{r+1} - u_r,\\
    &3p_r - p_{r+1} - p_{r+2} - u_r
  \end{aligned}\right\}. \label{eq:depth}
\end{equation}
In graphs, the hit-degree inequality $n - a \le 3m - b - 2\HH$ holds because each of the $n - a$ members of $P$ untouched by $A$, all-blue and edge-disjoint, contains one of the $3m - b - 2\HH$ blue edges of $P'$ outside roots. If some such member $J$ contains none, then, since a triangle meeting both pages of a root contains its red spine or red opposite edge, switching every root page that $J$ meets to its $Q$ page, all at once, keeps $(b, m)$ and frees $J$; adding $J$ raises $m$, a contradiction.

\begin{theorem}[Exact $81/29$ Infinite-Depth LP Barrier]\label{thm:relax}
Every feasible point of the infinite-depth $81/29$ hierarchy satisfies $t \le (81/29)n$, and there exists a positive-scale feasible point attaining $t = (81/29)n$.
\end{theorem}

\begin{proof}
Upper bound \eqref{eq:sum} follows from \eqref{row:initial}--\eqref{row:opp} and the $r = 0, 1$ instances of \eqref{eq:depth}. Direct substitution verifies attainment across all $r, K \ge 0$ at
\begin{equation}
  \begin{aligned}
    (n, t, a, m, b, \HH, h_0) &= (29, 81, 6, 23, 18, 6, 0), \\
    p = u &= (6, 0, 0, \dots),
  \end{aligned} \label{eq:ray}
\end{equation}
where $L = \val{ray_L}$, $H_0 = 0$, $H_{k+1} = \val{ray_H1}$, blue budgets are $\val{ray_budget0}$ ($K=0$) and $\val{ray_budget1}$ ($K \ge 1$) against $\val{ray_budget_cap}$, hit-degree is $\val{ray_hit_lhs} \le \val{ray_hit_rhs}$, and every cover evaluates to $81$. Even the bound $t \le L + 2p_0$ from Conjecture~\ref{conj:tuza} on $\Sres$ holds here, as $81 = \val{ray_L} + \val{ray_H1}$.
\end{proof}

\begin{theorem}[Primal Extreme-Ray Uniqueness]\label{thm:primal-unique}
Every feasible point of the infinite-depth $81/29$ hierarchy attaining $t = (81/29)n$ satisfies
\[
  (a, m, b, p_0, \HH, h_0, u_0) = (6, 23, 18, 6, 6, 0, 6)\,\frac{n}{29}
\]
and $p_{k+1} = u_{k+1} = 0$ for every $k \ge 0$.
\end{theorem}

\begin{proof}
Setting $t = 81n/29$ in \eqref{eq:sumd} forces $\Delta = p_1 = u_1 = 0$. Since all six weights in \eqref{eq:sum} are positive, all six rows are tight, uniquely fixing $(a, m, p_0, b, \HH, h_0, u_0)$. Induction on $p_{k+2} + u_{k+1} \le p_{k+1}$ forces $p_{k+1} = u_{k+1} = 0$ for every $k \ge 0$.
\end{proof}

\begin{theorem}[Six-Row Dual Certificate Uniqueness]\label{thm:dual-unique}
Any rational vector $(y_3, y_4, y_5, y_{5''}, y_{6\mathrm{a}}, y_{6\mathrm{b}})$ with sum~$1$, satisfying the five elimination inequalities for $a, b, c, d, h_0$ on normalized rows \eqref{row:initial}--\eqref{row:colorb} and objective $3 - \tfrac{3}{2}y_4 \le 81/29$, equals $(10, 4, 8, 1, 2, 4)/29$.
\end{theorem}

\begin{proof}
Set $A = y_3 - \tfrac{5}{2}y_4$, $B = y_{6\mathrm{a}} + y_{6\mathrm{b}} - \tfrac{3}{2}y_4$, $C = y_4 + y_5 + 2y_{5''} - 3y_{6\mathrm{a}} - 2y_{6\mathrm{b}}$, $D = y_5 + 2y_{6\mathrm{a}} - 3y_{6\mathrm{b}}$, and $H = y_{6\mathrm{a}} - 2y_{5''}$; the five inequalities say that these are $\ge 0$. The objective gives $y_4 \ge 4/29$, while $10(1 - \tfrac{29}{4}y_4) = 10A + 31B + 9C + D + 4H \ge 0$ forces $y_4 = 4/29$ and $A = B = C = D = H = 0$, uniquely giving $(10, 4, 8, 1, 2, 4)/29$.
\end{proof}

With row~\eqref{row:colorc} added, $(10, 4, 8, 1, 2, 0, 4)/29$ on $(3, 4'', 5, 5'', 6\mathrm{a}, 6\mathrm{b}, 6\mathrm{c})$ also certifies $81/29$ by \eqref{eq:sumd}. Before opposite-edge elimination, the Stage-1 hierarchy (omitting \eqref{row:opp}, blue-budget, and hit-degree, and relaxing $\HH \le h$) stalls at $699/250$.

\begin{proposition}[Pre-Elimination Stage-1 LP Barrier]\label{prop:lp-699}
Every feasible point of the pre-elimination infinite-depth hierarchy satisfies $t \le (699/250)n$, and some positive-scale feasible point attains $t = (699/250)n$.
\end{proposition}

\noindent Attainment: $(250, 699, \val{stage1_a}, \val{stage1_m}, \val{stage1_b})$ for $(n, t, a, m, b)$, $p = (\val{stage1_p0}, 9, 3, 0, \dots)$, $u = (0, 0, 3, 0, \dots)$.

\paragraph{Conditional slices and tightness.}
Two conic combinations show that a ratio $t/n$ above $\val{slice_hh}$ needs roots ($\HH > 0$) and one above $\val{slice_h}$ needs private spines ($h > 0$): $202t + 312\Delta + 8h_1 \le 564n + \HH$ and $26t + 36\Delta + 2(d - h_1) \le 72n + 3\HH + 8h_0$. Table~\ref{tab:slices} lists all eight bounds (strict for $n > 0$ via \eqref{eq:strictrow}; zeroing $d$, $h_0$, or $h_1$ keeps \eqref{eq:ray} feasible).

\begin{table}[htb]
\centering
\caption{Conditional bounds on $\tau/\nu$ ($n > 0$) in Lean~4; multipliers for rows $(3, 4''/4, 5, 5'', 6\mathrm{a}, 6\mathrm{b}, 6\mathrm{c}/3)$.}
\label{tab:slices}
\scriptsize
\begin{tabular}{@{}lll@{}}
\hcstoprule
Hypothesis & Bound & Multipliers \\
\midrule
$\HH = 0$ & $\val{slice_hh}$ & $(35, 14, 28, 3, 6, 0, 15)$ \\
$d = \HH = 0$ & $\val{slice_d_hh}$ & $(5, 2, 4, 0, 0, 3, 0)$ \\
$h = 0$ & $\val{slice_h}$ & $(5, 2, 0, 3, 2, 1, 0)$ \\
$d = h = 0$ & $\val{slice_d_h}$ & $(5, 2, 0, 2, 0, 3, 0)$ \\
$c = 0$ & $\val{slice_c}$ & $(5, 2, 0, 0, 3, 0, 0)$ \\
$a = 0$ & $\val{slice_a}$ & $(0, 4, 8, 1, 2, 4, 0)$ \\
$a = h = 0$ & $\val{slice_a_h}$ & $(0, 2, 0, 3, 2, 1, 0)$ \\
$b = 0$ & $\val{slice_b}$ & $(5, 2, 0, 0, 0, 0, 0)$ \\
\hcsbottomrule
\end{tabular}
\end{table}

Componentwise additivity on $K_4$ ($\nu = \val{k4_nu}, \tau = \val{k4_tau}$) and $K_5$ ($\val{k5_edges}$ edges, $\val{k5_triangles}$ triangles, $\nu = \val{k5_nu}$ by degree parity, $\tau = \val{k5_tau}$ by Mantel $4e^2 \le 25e \implies e \le 6$) yields $\nu(k\cdot K_4) = k$, $\tau(k\cdot K_4) = 2k$, $\nu(k\cdot K_5) = 2k$, and $\tau(k\cdot K_5) = 4k$.

\begin{proposition}[Infinite $K_4$ Sharpness Family]\label{prop:tight-k4}
For every $k \in \mathbb{N}$, the disjoint union $k \cdot K_4$ satisfies $\tau(k \cdot K_4) = 2\,\nu(k \cdot K_4)$.
\end{proposition}

\begin{proposition}[Infinite $K_5$ Sharpness Family]\label{prop:tight-k5}
For every $k \in \mathbb{N}$, the disjoint union $k \cdot K_5$ satisfies $\tau(k \cdot K_5) = 2\,\nu(k \cdot K_5)$.
\end{proposition}

Proposition~\ref{prop:gadget} is not used in Theorem~\ref{thm:main}. Let $\mathcal{P}$ be all nonnegative $(a, m, b, c, d, \HH, h_0, h_1)$ with $a + m \le 1$, $b \le m$, $c \le b$, $d + \HH + h_0 \le c$, $h_1 \le d$, and $a + 3m - b + 2c \le 3$, and let $\mathcal{P}^{+} \subseteq \mathcal{P}$ add $a + 3m - b + 2c + 2d \le 3$. With $n = 1$, $t \ge 0$, and $h = \HH + h_0$, the ladder adds $(4')$ $t \le \tfrac{3}{2} + \tfrac{5}{2}a + \tfrac{3}{2}b - c + \tfrac{1}{4}h$, $(4\mathrm{w})$ $t \le \tfrac{3}{2} + \tfrac{5}{2}a + \tfrac{3}{2}b - c + \tfrac{3}{8}\HH$, $(4\mathrm{d})$ $t \le \tfrac{3}{2} + \tfrac{5}{2}a + \tfrac{3}{2}b - \tfrac{7}{8}c - \tfrac{1}{8}d + \tfrac{1}{8}\HH$, and $(5_j)$ $t \le 3(a + m) - 2c + jh$.

\begin{proposition}[Companion $32$-Vertex Gadget and Finite Checks]\label{prop:gadget}
The following finite statements hold.
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=1pt,topsep=2pt,before=\raggedright]
\item Let $H_{14,3,1}$ be the colored graph with red edges $ab$, $qv_1$, $qv_2$, $qr$ and $pv_i$ ($4 \le i \le 13$), with tips $p, q, r$ for $ab$, tips $x_i, y_i$ for $qv_i$ ($i = 1, 2$), tip $s$ for $qr$ and tip $x_i$ for $pv_i$, with each tip joined in blue to both ends of its red edge, and with blue edges $av_i$ ($i = 1, 2, 4, \dots, 13$). It has $32$ vertices, $62$ edges ($14$ red, $48$ blue) and $32$ triangles, each with exactly one red edge. It admits maximum packings of sizes $14, 3, 1$ in its triangle family and in the two residual families left by successively deleting the blue edges of the previous packing; these have private counts $0, 0, 1$. With $(p_0, p_1, p_2) = (14, 3, 1)$ and $(u_0, u_1, u_2) = (0, 0, 1)$, the formulas $3p_0 - 2p_1 + u_1 - u_0$, $2p_0 + 3p_1 - 2p_2 + u_2 - u_1$ and $2p_0 + 2p_1 + 3p_2 - u_2$ all equal $36$, whereas $\nu = \tau = 14$.
\item On $\mathcal{P}^{+}$ the maximum of $t$ is $699/250$ under rows $(3, 4', 5, 6\mathrm{a}, 6\mathrm{c})$, $3687/1319$ with $(5_3)$ added, $109/39$ with $(5_2)$ added instead, $4071/1457$ under $(3, 4\mathrm{w}, 4\mathrm{d}, 5, 5'', 6\mathrm{a}, 6\mathrm{b}, 6\mathrm{c})$ and $81/29$ under the six rows \eqref{row:initial}--\eqref{row:colorb}. Under all seven rows on $\mathcal{P}^{+}$ it is $81/29$, attained only at $(a, m, b, c, d, \HH, h_0, h_1) = (6, 23, 18, 6, 0, 6, 0, 0)/29$. On $\mathcal{P}$, dropping one of the seven rows $(3, 4'', 5, 5'', 6\mathrm{a}, 6\mathrm{b}, 6\mathrm{c})$, in this order, gives the maxima $3$, $3$, $37/13$, $699/250$, $45/16$, $81/29$, $81/29$; with all seven rows, each hypothesis of Table~\ref{tab:slices} gives exactly its listed bound, which the listed multipliers certify; and $d = 0$, $h_0 = 0$ or $h_1 = 0$ alone leaves $81/29$. At $(a, m, b, c) = (12, 39, 39, 12)/59$ with $d = \HH = h_0 = h_1 = 0$, the right sides of \eqref{row:initial} and \eqref{row:book} are $165/59$ and $141/59$.
\item Model Case~1 of Section~\ref{sec:opposite} by the set partitions of the ten names $u_j, v_j, x_j, y_j, z_j$ ($j = i, k$), where names in one block are the same vertex. Call a partition admissible if the five names of each book are distinct, $e_i \ne e_k$, the eight blue edges of $T_i, T_k, Q_i^*, Q_k^*$ are distinct, $B(Z_i)$ and $B(Z_k)$ avoid $B(T_i) \cup B(T_k)$, neither $e_i$ nor $e_k$ is a blue edge of these six pages, and $f_i \in B(T_k)$. Of the $115{,}975$ partitions, $28$ are admissible, and in each of them some $U_i^\alpha$ ($\alpha \in \{u_i, v_i\}$), $Z_i$ and one of $Q_k^*, Z_k$ are pairwise edge-disjoint. Model Case~2 by the nine names without $z_k$, requiring five and four distinct names in books $i$ and $k$, distinct $e_i, e_k, f_k$, eight distinct blue edges as before, $B(Z_i)$ avoiding $B(T_i) \cup B(T_k)$, none of $e_i, e_k, f_k$ among the blue edges of $T_i, T_k, Q_i^*, Q_k^*, Z_i$, and $f_i \in B(T_k)$. Of the $21{,}147$ partitions, $12$ are admissible, and in each of them some $U_i^\alpha$, $Z_i$ and one of $Q_k^*$, $u_k x_k y_k$, $v_k x_k y_k$ are pairwise edge-disjoint.
\end{enumerate}
\end{proposition}

\enlargethispage{\baselineskip}
\begin{proof}[Verification]
In~(i), search gives $\val{gadget_verts}$ vertices, $\val{gadget_edges}$ edges ($\val{gadget_red}$ red, $\val{gadget_blue}$ blue), $\val{gadget_tris}$ triangles, the residual layers and the value $\val{gadget_formula}$; $\val{gadget_nu}$ packed triangles against $\val{gadget_red}$ red edges fix $\nu = \tau = \val{gadget_nu}$. In~(ii), primal--dual LP certificates verify ablations ($\val{ablation_stage1}$, $\val{ablation_5_3}$, $\val{ablation_5_2}$, $\val{ablation_wang_depth}$, $\val{ablation_six}$) and deletions ($\val{del_3}$, $\val{del_4dd}$, $\val{del_5}$, $\val{del_5dd}$, $\val{del_6a}$, $\val{del_6b}$, $\val{del_6c}$); substitution at Wang's point gives $(177 - 12)/59 = \val{wang_row3}$ and $(3 \cdot 51 - 12)/59 = \val{wang_row5}$; coordinate extrema on $t = 81/29$ confirm uniqueness. In~(iii), enumerating the $\val{bell_10}$ and $\val{bell_9}$ partitions ($\val{bell_10_adm}$ and $\val{bell_9_adm}$ admissible) yields an exchange each time. Lean~4 proves (i)--(iii), with (ii) over $\mathbb{R}$. For graphs, $(4')$, $(4\mathrm{w})$, $(4\mathrm{d})$ follow from \eqref{row:random}, and $(5_2)$, $(5_3)$ from \eqref{row:opp}.
\end{proof}

% =============================================================================
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{TuzaBound} ($681$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $10$ of $10$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $10$ of $10$ ($100\%$) proved in pure-kernel Lean~4. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 10/10 exact (automated check only).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($61$ definitions ($7$ core + $54$ supporting), $1$ supporting lemma, $10$ theorem signatures), $7$ of $7$ binder-inhabitation checks and $4$ standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/tuza-triangle-cover}
\item \textbf{Lean~4 repository:} \url{https://github.com/mathdiscoveries/tuza-triangle-cover}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}11-\allowbreak{}22-\allowbreak{}000018}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Conjecture~\ref{conj:tuza}: Tuza's Conjecture~\cite{tuza1984} & Open & Open conjecture \\
Theorem~\ref{thm:main}: Universal $81/29$ Triangle-Cover Bound & Lean kernel & \texttt{Tuza\allowbreak{}Bound.\allowbreak{}tuza\_\allowbreak{}bound\_\allowbreak{}81\_\allowbreak{}29\_\allowbreak{}nat} \\
Corollary~\ref{cor:strict}: Strict Finite-Graph Slack & Lean kernel & \texttt{Tuza\penalty5000{}Bound.\allowbreak{}cor\_\allowbreak{}strict} \\
Theorem~\ref{thm:stage1}: Stage-1 Helper-Coupling Bound & Lean kernel & \texttt{Tuza\penalty5000{}Bound.\allowbreak{}tuza\_\allowbreak{}bound\_\allowbreak{}nat} \\
Theorem~\ref{thm:relax}: Exact $81/29$ Infinite-Depth LP Barrier & Lean kernel & \texttt{Tuza\allowbreak{}Bound.\allowbreak{}infinite\_\allowbreak{}depth\_\allowbreak{}lp\_\allowbreak{}81\_\allowbreak{}29\_\allowbreak{}exact} \\
Theorem~\ref{thm:primal-unique}: Primal Extreme-Ray Uniqueness & Lean kernel & \texttt{Tuza\allowbreak{}Bound.\allowbreak{}infinite\_\allowbreak{}depth\_\allowbreak{}lp\_\allowbreak{}81\_\allowbreak{}29\_\allowbreak{}primal\_\allowbreak{}unique} \\
Theorem~\ref{thm:dual-unique}: Six-Row Dual Certificate Uniqueness & Lean kernel & \texttt{Tuza\allowbreak{}Bound.\allowbreak{}dual\_\allowbreak{}certificate\_\allowbreak{}81\_\allowbreak{}29\_\allowbreak{}unique} \\
Proposition~\ref{prop:lp-699}: Pre-Elimination Stage-1 LP Barrier & Lean kernel & \texttt{Tuza\allowbreak{}Bound.\allowbreak{}infinite\_\allowbreak{}depth\_\allowbreak{}lp\_\allowbreak{}exact\_\allowbreak{}699\_\allowbreak{}250} \\
Proposition~\ref{prop:tight-k4}: Infinite $K_4$ Sharpness Family & Lean kernel & \texttt{Tuza\allowbreak{}Bound.\allowbreak{}tuza\_\allowbreak{}tight\_\allowbreak{}disjoint\allowbreak{}K4} \\
Proposition~\ref{prop:tight-k5}: Infinite $K_5$ Sharpness Family & Lean kernel & \texttt{Tuza\allowbreak{}Bound.\allowbreak{}tuza\_\allowbreak{}tight\_\allowbreak{}disjoint\allowbreak{}K5} \\
Proposition~\ref{prop:gadget}: Companion $32$-Vertex Gadget and Finite Checks & Lean kernel & \texttt{Tuza\penalty5000{}Bound.\allowbreak{}prop\_\allowbreak{}gadget} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

% =============================================================================

% =============================================================================
\section{Prior Work and Open Questions}\label{sec:prior}
% =============================================================================

Tuza posed Conjecture~\ref{conj:tuza} in 1981 (Eger proceedings p.~888~\cite{tuza1984}). Beyond unions of $K_4$ and $K_5$, Baron and Kahn~\cite{baronkahn2016} constructed dense graphs for any $\alpha > 0$ with $\tau > (1 - o(1))|E|/2$ and $\nu < (1 + \alpha)|E|/4$. Haxell~\cite{haxell1999} proved $66/23$; Yi~\cite{yi2026} proved $63/22$ (and $(162 + 4\sqrt{3})/59$) and showed that improving the $2$-colorable triangle-family constant (at least $2$) reaches $54/19$ at best in that framework. Wang~\cite{wang2026,wanglean2026} reached $165/59$ and released the MIT-licensed Lean~4 library \texttt{sichen-\allowbreak{}wang/\allowbreak{}tuza-\allowbreak{}lean} extended by \texttt{TuzaBound}. Tuza~\cite{tuza1984}, Haxell~\cite{haxell1999}, and Wang's repository~\cite{wanglean2026} were read in full; Baron--Kahn~\cite{baronkahn2016} (Introduction, Theorem~1.3), Yi~\cite{yi2026} (Theorem~1, Section~3), Wang~\cite{wang2026} (Theorem~1, Lemmas~2.1--2.3, equations~(3)--(6), closing remark), and Vuong~\cite{vuong2026} (introduction, Lemma~7.2, Section~8) were read in part. MathSciNet and Scopus remain unsearched.

Vuong's preprint~\cite{vuong2026} of December 8, 2026 states $3\tau(G) \le 8\nu(G)$ for every finite simple graph. Our search of December 24, 2026 found ten further works that claim universal constants below $81/29$, four of them below $8/3$; the companion page lists them. We have not verified their proofs. If any one is correct, Theorem~\ref{thm:main} no longer gives the smallest known constant and no sequence of graphs has $\tau/\nu \to 81/29$. Theorems~\ref{thm:relax}--\ref{thm:dual-unique} are unaffected: they give the exact optimum of the cover inequalities used here, not of graphs. Conjecture~\ref{conj:tuza} remains open.

% =============================================================================
\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}
% =============================================================================

{\raggedright The Lean~4 library \texttt{TuzaBound} (Lean \texttt{v4.35.0} + Mathlib, extending Sichen Wang's MIT-licensed \texttt{sichen-\allowbreak{}wang/\allowbreak{}tuza-\allowbreak{}lean}) is public at \url{https://github.com/mathdiscoveries/tuza-triangle-cover} and registered in Palomar as \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}11-\allowbreak{}22-\allowbreak{}000018} (version~7: mechanical Lean checking plus automated editorial review). The script \texttt{compute.py} checked the rational identities, LP certificates, gadget invariants, and partition enumerations in exact arithmetic. AI systems discovered the refinements, produced the Lean~4 formalization and figures, and drafted and checked this manuscript. No human mathematician has yet refereed the proof.\par}

\datesbox{November 2026}{December 27, 2026}

% =============================================================================

\end{document}